\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,longtable,array,calc}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newtheorem{theorem}{Theorem}
\title{Sharp weighted bisection guarantees for bridgeless triangle-free cubic graphs of orders twelve and fourteen}
\author{Zackary Loevseth}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine exact weighted bisection guarantees within the finite classes of connected, bridgeless, simple, triangle-free cubic graphs of orders 12 and 14. Edge weights are arbitrary nonnegative reals summing to one, including zero-weight edges of the underlying graph. The minimum possible maximum bisection weights are $7/9$ at order 12 and $15/19$ at order 14. There are two extremal isomorphism classes at each order, each with unique minimizing weighting up to the labeling of the graph. We also compute the sharp dependence on a common lower floor $t$ for every edge weight: $7/9$ throughout $0\le t\le1/18$ at order 12, and $\max\{(15+4t)/19,(7+6t)/9\}$ throughout $0\le t\le1/21$ at order 14. Minimum uniform multiset sizes for optimal bisection distributions on the four extremizers are 18, 18, 38 and 38. The classifications are computer-assisted using complete finite graph enumeration and matching exact rational certificate pairs; the order-12 counterexample and order-14 extremal weight constructions also have short analytic proofs. This concerns two fixed orders only, and does not settle a general-order bound or assert publication priority.
\end{abstract}
\section*{Introduction}
A bisection of a graph partitions the vertices into two shores with cardinalities differing by at most one. For even order, both shores have the same size. Weighted bisections of triangle-free subcubic graphs are the subject of lower bounds including the $11/15$ guarantee for bridgeless triangle-free cubic graphs~\cite[Theorem 2.5]{GGYZ} and the $11/15$ bound excluding the claw~\cite[Theorem 1.2]{WZ}. Hausmann~\cite[Theorem 1.1]{Hausmann} proves the asymptotic weighted bisection bound $(15/19-C/n)w(G)$ for an absolute constant $C$. The question considered here is a derived finite-order specialization: does a zero-loss $15/19$ guarantee hold at each of orders 12 and 14 for the restricted cubic, simple, bridgeless, connected, triangle-free class? It is not stated as a conjecture by Hausmann and the order-12 disproof is consistent with that theorem. The Petersen graph at order 10 gives no fixed-order sharpness assertion at 12 or 14. The $15/19$ bound on unrestricted cuts~\cite{HausmannMC} imposes no balance and is a different problem.

Write $\delta(S)$ for the set of edges with precisely one endpoint in the shore $S$. For a fixed graph $G$ and a nonnegative real weighting $w$ of total one, put
\[
 b(G,w)=\max_{|S|=|V(G)|/2}w(\delta(S)),\qquad
 v(G)=\min_{w\ge0,\ \sum w_e=1}b(G,w).
\]
Let $B_n(t)$ denote the minimum of $b(G,w)$ over connected, bridgeless, finite simple triangle-free cubic graphs of order $n$ and normalized weights satisfying $w_e\ge t$ on all edges. A zero weight does not remove the edge from the graph or alter its adjacency. Isomorphism classes refer to the unweighted underlying graphs. Edgewise distributions over bisections are an established method~\cite[Lemma 2.1]{WZ}. Here we use complete finite enumeration and matching weighting/distribution certificates to obtain exact values. The inequalities hold for arbitrary feasible real weights, not merely rational inputs.

\begin{theorem}
In the specified classes at orders 12 and 14,
\[
 B_{12}(t)=\frac79\quad(0\le t\le1/18),\qquad
 B_{14}(t)=\max\{(15+4t)/19,\,(7+6t)/9\}\quad(0\le t\le1/21).
\]
There are exactly two underlying isomorphism classes attaining each order's minimum at $t=0$, and on each of them the minimizing weighting on the fixed labeled edges is unique. These graphs admit optimal uniform multisets of bisections of sizes 18 and 38, respectively, with no smaller uniform multiset attaining the edgewise crossing guarantees. Repetitions are allowed; minimum support size among arbitrary probability distributions is not asserted.
\end{theorem}
At order 12 the answer to the derived $15/19$ question is negative, already with uniform positive weights. At order 14 it is affirmative; the $15/19$ lower bound is strict for every strictly positive weighting, while zero-weight edges can attain equality. The uniform floor and equality/multiset questions refine the original frozen finite optimization question. The full graph-class classification relies on exact finite computations. We give the direct examples and the finite certificate argument below; computational reproduction and the limited formal verification scope are described subsequently.
\section{A 12-vertex counterexample}\label{a-12-vertex-counterexample}

Take the cycle \(0,1,\ldots,11,0\), plus the perfect matching \[
 08,\quad16,\quad29,\quad37,\quad(4,10),\quad(5,11).
\] Here 08 denotes the edge joining 0 and 8. This is simple and cubic. The cycle remains connected and spanning as a path if any cycle edge is deleted. It survives deletion of a chord. A triangle could use at most one chord, and no chord has circular length two. Give all 18 edges weight \(1/18\).

The following rows are pentagons, closed by returning to the first entry.

\begin{verbatim}
 0  1  2  9  8
 0  1  6  5 11
 0  1  6  7  8
 0  8  9 10 11
 1  2  3  7  6
 8  7  3  2  9
 5  6  7  3  4
10  9  2  3  4
\end{verbatim}

Every cut misses an edge on each pentagon. Each edge occurs in at most three rows, so at least three distinct edges are missed. In a cubic graph the two sides of a bisection span the same number of edges, by summing degrees on each side and subtracting the crossing edges. Hence the total missed is even, at least four. Alternating vertices on the cycle cross all 12 cycle edges and exactly two chords, attaining 14. Thus \[
 b(G,w)=14/18=7/9<15/19\qquad(7\cdot19=133<135=15\cdot9).
\]

All 462 bisections, taking the shore containing 0, appear in output/witness.tsv. The counts for crossing sizes 6, 8, 10, 12, 14 respectively are 30, 132, 180, 90, 30. The upper bound holds for every allowed floor t because this same uniform weighting is always feasible.

\section{Certificates for the sharp lower bounds}\label{certificates-for-the-sharp-lower-bounds}

Write \(a_{Se}=1\) if e crosses S, and 0 otherwise. A multiset of bisections, chosen uniformly with repetitions, defines crossing probabilities \(p_e\). If \(p_e\ge c\) for all e, then \[
 b(G,w)\ge\sum_e w_ep_e\ge c.
\] Conversely a single normalized weighting w with every row satisfying \(a_S w\le c\) proves \(v(G)\le c\). Thus a pair of matching certificates proves the value with no numerical tolerances and no need to invoke a duality theorem.

The exhaustive enumeration and certificate verification are detailed in the appendix and the companion evidence archive. The exact class counts from the companion output/audit.tsv are

{\small \begin{longtable}[]{@{}lrrrrrrr@{}}
\toprule\noalign{}
n & classes & 7/9 & 15/19 & 4/5 & 11/13 & 6/7 & 1 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
12 & 22 & 2 & 0 & 14 & 0 & 1 & 5 \\
14 & 109 & 0 & 2 & 91 & 1 & 2 & 13 \\
\end{longtable}}

Each column after the class count means the number of graphs with that exact value of v. The 12-vertex minimum holds for all t because restricting weights cannot decrease the minimum, and the uniform example still works.

For n = 14 let \(p_e\ge c\) and \(\sum_e p_e\ge T\). Subtract t from all 21 weights. The remaining mass is \(1-21t\), so \[
 b(G,w)\ge t\sum_e p_e+\sum_e(w_e-t)p_e\ge tT+(1-21t)c.
\] For each of the 109 graphs, input/floor.tsv supplies a first multiset with \((c,T)=(15/19,319/19)\) and a second with \((c,T)=(7/9,17)\). These yield both affine terms in the stated maximum. They intersect at \(t=1/39\), with common value \(31/39\).

\section{The order-14 examples and the matching upper envelope}\label{the-order-14-examples-and-the-matching-upper-envelope}

Use vertices \(x,y,u_i,v_j,p_{ij},q_{ij}\) for \(i,j\in\{0,1\}\), with x and y singletons. Join xy, the four spokes \(xu_i,yv_j\), the eight edges of the four paths \(u_i p_{ij} v_j\), and the four stems \(p_{ij}q_{ij}\). Finally cycle the q vertices in either order

\begin{itemize}
\tightlist
\item
  C uses \(00,01,10,11,00\).
\item
  D uses \(00,01,11,10,00\).
\end{itemize}

Both graphs are simple, connected, cubic and triangle-free. Indeed the core after omitting xy and the q vertices is bipartite with the four u and v vertices on one side. The ends of xy have no common neighbor, and distinct q vertices have distinct stem neighbors. Each core edge including xy lies on a pentagon \(x u_i p_{ij} v_j y x\), each rim edge lies on the q cycle, and each stem lies on a cycle using a second stem and paths in the core and rim. Thus there are no bridges.

At t = 0 use integer weights W with 3 on xy, 0 on the rim and 1 elsewhere, then divide by 19. Every bisection misses W-weight at least 4. If xy is missed, crossing all other positive edges would place x, y and all four p vertices together opposite the other eight vertices. This is unbalanced, so at least one more unit is missed.

If xy crosses, let i be the number of missed x spokes and j the number of missed y spokes. Among the four length-two paths between u and v, exactly \((2-i)(2-j)+ij\) have endpoints on opposite sides and must each miss an edge. Among x, y and the four spoke ends, one side has \(3+i-j\) vertices and the other \(3-i+j\). Crossing every stem puts one vertex of each stem on each side. Thus at least \(|i-j|\) stems must be missed to restore balance. Total missed weight is at least \[
 i+j+(2-i)(2-j)+ij+|i-j|=4+2(ij-\min(i,j))\ge4.
\] This proves the upper bound \(15/19\) for C and D.

Use D for the entire t interval. In D, neighboring q vertices on the rim have index pairs sharing a row or column. They give four further pentagons, each consisting of that rim edge, two stems and the two edges from the corresponding p vertices to their common u or v. Add one copy of each of these four pentagon incidence vectors to W. The new weights sum to 39, their minimum is 1, and every bisection misses at least \(4+4=8\) units. Normalizing gives the upper bound \(31/39\) at \(1/39\).

At \(t=1/21\) the weights are uniform. Among the eight pentagons just described, xy occurs four times and every other edge at most twice. Two edges can therefore hit at most six of the eight, so every cut misses at least three edges. Bisection parity forces four misses, giving the upper bound \(17/21\).

Interpolate the normalized weightings linearly between consecutive breakpoints \(0,1/39,1/21\). The edge floor is respected by linearity. Each bisection's weight interpolates linearly, so the maximum is at most the interpolant of the endpoint bounds. The two resulting segments equal the two lower bounds on their respective intervals, proving the formula.

\section{Equality and minimum uniform multiset sizes at t = 0}\label{equality-and-minimum-uniform-multiset-sizes-at-t-0}

At order 12 the two extremizers are the example above (A) and the 12-cycle plus matching (B) \[
 (0,4),(1,6),(2,8),(3,10),(5,9),(7,11).
\] Both have uniform extremal weights. At order 14 the two are C and D with W divided by 19. The maps in the companion output/models.log identify the four constructions with their canonical representatives.

For a fixed one of A, B, C, D take the displayed minimizing vector w and let R contain all rows \(a_S\) attaining \(a_S w=v(G)\), modulo complement. The full column of the companion table input/extreme.tsv supplies a probability distribution positive on every row of R, supported there, with every edge covered with probability at least \(v(G)\). For any other minimizing weighting u, all rows have \(a_S u\le v(G)\) and their expectation under this distribution is at least \(v(G)\). Equality must hold for every row of R. Thus \(R(u-w)=0\). Exact rational elimination gives

{\small \begin{longtable}[]{@{}lrrrr@{}}
\toprule\noalign{}
graph & rows & rank & columns & shortest uniform multiset \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A & 30 & 18 & 18 & 18 \\
B & 27 & 18 & 18 & 18 \\
C & 96 & 21 & 21 & 38 \\
D & 96 & 21 & 21 & 38 \\
\end{longtable}}

Full column rank proves uniqueness, including on the zero-weight edges.

To prove the last column, suppose q equiprobable bisections, with repetitions allowed, cover each edge with probability at least \(a/b=v(G)\) in lowest terms. Against w equality of expectations forces every edge of positive weight to be crossed exactly \(qa/b\) times. Hence b divides q. The support of each extremal weighting contains a pentagon. Summing these crossing counts on that pentagon gives \(5qa/b\), which must be even since every cut crosses a cycle evenly. In all four cases a is odd, so \(2b\) divides q. The short column of the companion table input/extreme.tsv realizes \(2b\) in each case. This counts a uniform multiset, allowing repetitions. It does not minimize support size among arbitrary probability distributions.

\section*{Discussion and limits}
At order 12 the explicit uniform example would require $C\ge8/57$ in Hausmann's general lower bound when evaluated on this example alone, but it yields no improvement to the general necessary bound from the Petersen graph. At order 14 the finite class achieves $15/19$ without an asymptotic loss and strict positivity of all weights gives the stronger first segment. This does not establish the zero-loss statement for other orders or graph families. Neither arbitrary subcubic graphs with leaves, disconnected graphs, nor multigraphs are included. The floor ranges follow from the 18 or 21 normalized edge coordinates. The uniqueness proof includes zero coordinates, and uniform multiset repetitions count toward its size.

The computational method is finite. Matching exact rational upper/lower certificates eliminate dependence on numerical solver tolerance; coverage of the class and enumeration of bisections remain essential. A separately tested restriction to order-14 bisections crossing at least 17 edges could not certify the first lower line at the breakpoint on graph D. The retained result uses the less restrictive expected cardinality $319/19$. The final slope is $4/19$ at zero, not the $6/19$ suggested by exploration on graph C.

Prior searches found no exact fixed-order weighted classification, sharp floor functions, or uniqueness statements matching the above, but public index limitations and concurrent or unpublished work preclude priority assertions. Small unweighted counterexamples could already be known in graph tables. No assertion of a general-order improvement follows.
\appendix
\section{Graph generation and isomorphism reduction}\label{graph-generation-and-isomorphism-reduction}

All graph6 words use short headers. Subtract 63 from the first character code to obtain n.~Decode subsequent characters minus 63 as six bits each, most significant first. For columns \(j=1,\ldots,n-1\) and within each column \(0\le i<j\), the next bit describes edge \(ij\). Right padding is zero. The retained 1 bits in this order give the coordinates of a weight vector. All vertex labels start at 0. The tables are plain tab-separated text without quotation or escape conventions.

For a connected cubic graph, bridgelessness is equivalent to two-connectivity. A cut vertex would distribute its three incidences over at least two components, so one component would have just one incident edge to it, a bridge. Conversely a bridge in a simple cubic graph has nontrivial shores, so its endpoints are cut vertices.

\begin{itemize}
\tightlist
\item
  The independent generator in code/ears.cpp starts with all cycles of length 4 through 14. Adjoin a path between distinct current degree-two vertices with k fresh internal vertices (k may be zero). For k = 0 reject adjacent endpoints or endpoints with a common neighbor. For k = 1 reject adjacent endpoints. These are exactly the ways an extension could duplicate an edge or introduce a triangle. Adding such a path preserves two-connectivity, since after deletion of any one vertex every surviving new segment still attaches to the connected old remainder. Each extension increases the excess of edges over vertices by one. Twice this excess equals the number of degree-three vertices, with equality to n precisely in the cubic case.
\item
  For coverage, start with a cycle of a target graph. As long as vertices remain outside the growing subgraph, any component outside must attach to two distinct vertices in the subgraph. Otherwise deleting the sole attachment disconnects this component from the rest of the cycle. Connect two such vertices through the component by a simple path. Once all vertices are present, add the remaining edges as paths with k = 0. All steps stay within the target. Each endpoint already has degree at least two, hence it has degree exactly two just before the addition. The search visits smaller orders first and at fixed order smaller excesses first. This covers all allowable constructions.
\item
  For isomorphism reduction, start with a single ordered cell. Refine each cell by the vectors of neighbor counts into all current cells, lexicographically ordering the subcells. A base-four integer is exact since counts are at most three and 14 digits fit in 28 bits. Once stable, individualize each possible element of the first nonsingleton cell in turn and recurse. Take the least graph6 word at the resulting discrete partitions. An isomorphism preserves all splits and transports the entire branching procedure. Equal words in turn give an explicit isomorphism. Thus one word per class suffices at intermediate stages.
\item
  The second enumeration is nauty 2.9.3 geng with -Ct -d3D3 for n in 6, 8, 10, 12, 14. These mean biconnected, triangle-free, minimum degree three and maximum degree three. See input/geng.g6 and input/geng.log. The source tarball was \url{https://pallini.di.uniroma1.it/nauty2_9_3.tar.gz} with SHA-256 \texttt{9fc4edae04f88a0f5883985be3b39cf7f}\allowbreak\texttt{898fd6cc96e96b9ee25452743cc1b5b}. Replay from stored inputs does not require nauty.
\item
  output/ears.tsv records intermediate bag sizes. output/graphs.g6 records the ear representatives. Each line in output/maps.tsv gives a geng word, its matching ear representative and a permutation written as individual hexadecimal digits, from ear labels to geng labels. The solver checks a bijection. The Python audit independently checks every mapped adjacency, exact degree, absence of triangles, connectivity after every edge deletion and bipartiteness.
\end{itemize}

\section{Two calculations of each value}\label{two-calculations-of-each-value}

Each bisection has exactly one shore containing vertex zero. This gives \(\binom{n-1}{n/2-1}\) possibilities, 462 and 1716 respectively at the requested orders. A stored mask has bit i set exactly when vertex i is on that shore. A distribution is represented by space-separated mask:count pairs. Its denominator is the sum of the positive integer counts. The list of nonnegative integer weights is divided by its sum.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  code/solve.py constructs the crossing matrix by bit shifts. A linear program maximizes the minimum crossing probability subject to probabilities summing to one. SciPy/HiGHS produces a candidate distribution and dual edge prices. Both are rationalized and checked exactly. The resulting certificates are input/lp.tsv.
\item
  code/packing.cpp reads just the graphs. With columns indexed by S, let \(M_{eS}=1-a_{Se}\) indicate a missed edge. For a bipartite graph there is an all-crossing bisection, found directly. Otherwise this program solves the packing problem of maximizing \(\sum_S z_S\) subject to \(Mz\le\mathbf1\) and \(z\ge0\). Every column has at least one miss, so every variable is bounded by one. It starts with the identity slack basis and applies a primal simplex calculation with integer arithmetic and Bland's tie rules. If B is the basis, the stored matrix is \(X=D B^{-1}\). For entering column h and leaving row i put \(a=Xh\). With positive pivot \(a_i\), update D to \(a_i\), keep row i and change every row j other than i to \((a_i X_j-a_j X_i)/D_{\rm old}\). These are the usual inverse updates with determinant scaling. Every division is checked, the pivot, inverse entries and ratio terms are bounded in code, and the replay uses signed-overflow trapping.

  At termination the program supplies nonnegative integer packing and edge vectors Z and W of the same sum Q with \(MZ\le D\mathbf1\) and \(W^TM\ge D\mathbf1^T\). The latter follows by testing every column's reduced cost, including slacks for nonnegativity. Dividing both vectors by Q proves the common value \(1-D/Q\). The exported certificates in output/packing.tsv suffice independently of the pivot algorithm. The pivot transcript summary in output/pivots.tsv omits bipartite graphs.
\item
  code/audit.py transfers each certificate to the geng labels and enumerates actual vertex combinations containing the image of vertex zero. Membership tests evaluate the crossing rows. Integer sums and Python rational arithmetic check all lower inequalities, all upper inequalities and matching values for both methods. The cut counts in the audit are 10,164 at order 12 and 187,044 at order 14. Smaller orders provide 836 additional test cases, including the Petersen value 11/15 at order 10. output/audit.tsv and output/audit-packing.tsv record the uniform maximum, number of ties for each proposed weighting and the extra extremal checks. Ties may differ between optimal weightings on other graphs.
\end{enumerate}

\section{Extra certificates}\label{extra-certificates}

The original code/refine.py is optional discovery code (not needed for the stored certificate replay). For each extremizer it maximizes the smallest mass among all maximizing rows, then separately searches for a uniform multiset of size twice the reduced denominator. For the floor inequalities it solves a feasibility program for each of the two pairs (c,T) in the proof. A separate upper program imposes minimum edge weight 1/39 on D. The saved inputs avoid reliance on these optimizers.

The audit checks the exact support of the full distributions, recomputes rational row ranks by eliminating each leading pivot in order, checks the short distributions and finds a pentagon on positive edges. For each of the 218 floor distributions it checks the least edge crossing count and sum of all crossing counts against the specified lower bounds. It scans all bisections for the breakpoint weighting. code/models.py checks the label maps, W, uniform weights, and the four added pentagons against the certificates. code/witness.py uses the elementary 12-cycle construction without reading a graph or certificate file.

\section{Lean scope}\label{lean-scope}

With Lean 4.19.0 and bundled Std, lean/Witness.lean checks by kernel reduction the upper bound on the explicit 12-variable cut sum for every balanced Boolean assignment and the attaining assignment. The file also checks edge count, label range, looplessness, all cycle adjacencies, degrees and absence of triangles for the listed edge set. The printed axiom lists are empty. A subsequent 19-target Lean 4.37.0-rc1 companion rechecks those three statements and checks the finite expected-cut identity, the weighted-average upper bound, the floor shift and remaining-mass identity, the general conditional weak-dual floor bound, the two affine lines and their intersection, and normalization and the upper-bound inequality under interpolation. It also checks the three unnormalized endpoint cut bounds for the explicit graph D (15, 31 and 17) over all balanced Boolean assignments, a single attaining assignment, the corresponding weight sums and listed adjacency facts. The finite cut expressions are linked to the displayed graph edges on paper, not by a formal graph correspondence theorem. The actual certificate distributions for the 22 and 109 graph classes, their coverage and classification, bridge avoidance, uniqueness and shortest multiset claims, and the whole minimum theorem are not Lean-formalized. These checks are partial; no official comparator verification is claimed.

\section{Independent reconstruction and scope}
The archived independent mathematical review checked the complete 67-file manifest of the original finite proof packet and both subordinate manifests. It used a separate breadth-first-search labeling enumeration, not the author's ear extension generator or \texttt{geng}. In discovery order processed vertices have fixed adjacency rows and no edges are set between unprocessed vertices. For every row choose every subset of already-discovered later neighbors with spare degree and no common neighbor with the current vertex; allocate remaining slots to fresh consecutive labels. Empty queues before all vertices are processed signal disconnection, and at completion connectivity is tested after deleting each edge. Every connected target admits such an ordering: start BFS at any vertex and order each newly discovered group of neighbors. A triangle would be rejected upon setting its last edge.

For each supplied representative the independent checker enumerated all its BFS labelings by all roots and all permutations of newly discovered neighbors. Isomorphic graphs give identical sets of labeled edge sets, and equality of a labeled edge set yields an isomorphism. Their sets were pairwise disjoint; their union exactly matched the separate generated sets (1,897 and 34,715 distinct labeled words at orders 12 and 14 respectively, not counts of unlabeled classes). The 131 maps to the stored \texttt{geng} classes were also checked. The per-class value audit independently enumerated 10,164 and 187,044 bisections for each of the two supplied certificate sets, and verified the 218 floor distributions over the order-14 graphs. It also verified all explicit extremal constructions, all tight rows and the full ranks on the four extremizers using modular elimination modulo 101; a nonzero maximal minor modulo 101 also survives over the rationals and reals. The independent review's three explicit Lean witness checks exited successfully using Lean 4.19.0: \texttt{Q649.upper}, \texttt{Q649.attain} and \texttt{Q649.facts} have empty axiom reports. These concern the upper bound on the particular 12-variable Boolean sum, attainment by an explicit assignment and the listed adjacency facts, not the general finite classification. The bridge argument and connection between the cut expression and listed edges were checked on paper.

The original and independent finite verification archives contain complete graph6 words, certificates, code, checksums and logs, including the transcribed uniform weight witness on order 12. The ancillary supplement contains selected original certificate data and checkers, exact C++ and graph6 byte payloads with restoration instructions, and a reader-facing adaptation of the independent checker. Its mathematical body is unchanged; only the input-loading and manifest-checking prefix is adapted to the selected files. A fresh replay of the selected original certificate checkers matched the archived output byte for byte. The independent Python checker was also rerun on the restored selected tree and reproduced the stated class counts, bisection counts, floor distributions, extremal witness ranks, and endpoint bounds. The separate exhaustive graph generator and C++ packing regeneration were not rerun in this check. No formal proof of the class-wide constants is claimed.

\paragraph{AI assistance.}
AI-assisted research was used to develop the mathematical arguments, enumeration and exact certificate programs, and manuscript text. Separate AI-assisted computational review reconstructed the graph classes and audited the certificates; a subsequent Lean companion checked the limited statements described above. These computational and proof-assistant checks are distinct from conventional peer review.

\end{document}